\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Uniform Hausdorff stability for Hemmi polygons},
            pdfauthor={Yiheng Fang}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\disk}{\mathbb D}
\newcommand{\dd}{\,d}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ca}{c_*}
\newcommand{\sa}{s_*}
\newcommand{\HH}{d_{\mathrm H}}
\newcommand{\TT}{\mathbb T}
\newcommand{\rot}{\mathcal R}

\title{Uniform Hausdorff stability for Hemmi polygons}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Dividing each arc of the unit-width Reuleaux triangle into \(n\) equal
parts and joining consecutive division points gives a polygon \(H_n\).
Among planar convex bodies of diameter one and perimeter \(P(H_n)\),
this polygon minimizes area. We prove that the best constant in the
quadratic Hausdorff stability inequality for this minimum has order
\(n^{-2}\), uniformly for \(n\ge 2\). An exact area identity for the
difference body controls the angular displacement of the width profile
of the original body over a full turn. A constant-width completion fixes the orientation
of the polygon and controls the support near its three corners.
For sharpness we redistribute the subdivision angles on one arc and
split a chord on another to preserve the perimeter exactly.
\end{abstract}

\section{Introduction}

Let \(R\) be the intersection of the three closed unit disks centered
at the vertices of a unit equilateral triangle. We call these vertices
the \emph{corners} of \(R\). Each arc of \(\partial R\) subtends an angle
\(\pi/3\) at the opposite corner. For an integer \(n\ge 2\), divide each
arc into \(n\) equal parts and take the convex hull of all division points,
including the corners. We call the resulting \(3n\)-gon \(H_n\) the
\emph{Hemmi polygon}. Write
\begin{equation}\label{parameters}
 a=\frac{\pi}{6n},\qquad
 p_n=6n\sin a,\qquad
 a_n=\frac{3n\sin(2a)-\sqrt 3}{2}.
\end{equation}
The diameter, perimeter and area of \(H_n\) are \(1,p_n,a_n\),
respectively.

Throughout, a convex body is a compact convex subset of \(\R^2\) with
nonempty interior. Denote its area by \(A\) and its perimeter by \(P\).
Let \(\disk\) be the closed unit disk centered at the origin. The
Hausdorff distance \(\HH(K,L)\) is the smallest \(r\ge 0\) such that
\(K\subset L+r\disk\) and \(L\subset K+r\disk\). Put
\[
 d_n(K)=\inf_g \HH(K,gH_n),
\]
where \(g\) ranges over all Euclidean isometries, including reflections.
The infimum is attained since the translations in any minimizing
sequence are bounded and the orthogonal group is compact.

Hemmi's inequality for area at prescribed diameter and perimeter
\cite[p.~792]{Hemmi} gives \(A(K)\ge a_n\) when
\(\diam K=1\) and \(P(K)=p_n\). Indeed, at these perimeters his
parameter \(\theta\) equals \(a\) and
\(\lfloor\pi/(2\theta)\rfloor=3n\).
We study the best quadratic stability constant
\[
 c_n=\inf\left\{
  \frac{A(K)-a_n}{d_n(K)^2}
  \ \middle|\ \diam K=1,\ P(K)=p_n,\ d_n(K)>0
 \right\}.
\]

\begin{theorem}\label{main}
There are absolute constants \(0<c<C\) such that
\[
 \frac{c}{n^2}\le c_n\le \frac{C}{n^2}
 \qquad\text{for every integer } n\ge 2.
\]
In particular, every planar convex body of diameter one and perimeter
\(p_n\) satisfies \(A(K)-a_n\ge c n^{-2}d_n(K)^2\), with
\(A(K)=a_n\) precisely for the isometric copies of \(H_n\).
\end{theorem}

As \(n\) tends to infinity, \(p_n\) increases to \(\pi\) and \(H_n\)
converges to \(R\). At perimeter \(\pi\), a body of diameter one has
constant width by the integral formula for perimeter. The
Blaschke--Lebesgue theorem then gives the minimum \(A(R)\), and
B\"or\"oczky and Sagmeister \cite[Theorem~1.3, arXiv version]{BS}
bound the Hausdorff distance to a suitable copy of \(R\) linearly
in the area excess. The degeneration of \(c_n\) arises from variations
of the individual chords. In Section~\ref{sec:upper} we construct
bodies at distance of order \(n^{-2}\) from the orbit of \(H_n\)
whose area excess is of order \(n^{-6}\).

\subsection*{Outline of the proof}
For the difference bodies \(B=K-K=\{x-y:x,y\in K\}\) and
\(Q=H_n-H_n\), the mixed area \(V\) gives the identity
\begin{equation}\label{split}
 A(K)-a_n=\frac{A(B)-A(Q)}{2}
           +\frac{\sqrt 3}{2}-V(K,-K).
\end{equation}
The body \(B\) lies in \(\disk\) and has the same perimeter as the
regular inscribed \(6n\)-gon \(Q\). The related problem of maximizing
perimeter at given area inside a disk was solved by Bogosel
\cite[Theorem~6, arXiv version]{Bogosel}. At area \(A(Q)\) the
maximizer is \(Q\) up to rotation. In Section~\ref{sec:identity} we
derive a formula for the first term of \eqref{split} that measures
both the positions of supporting
lines and the distances of their contact points from the unit circle.

The support function of \(B\) is the width of \(K\). For \(Q\) this
function is a sequence of cosine arcs of period \(2a\).
Lemma~\ref{phase} in Section~\ref{sec:phase} reconstructs the angular variable
modulo \(2a\) from a support function and its derivative. Controlling
the integral of the angular error over the whole circle keeps the
estimate uniform in the number of arcs.

The second term in \eqref{split} controls the position of \(K\) near
the corners of a single copy of \(R\). We use a constant-width
completion to locate this copy. The estimates at the corners fix the
angular origin for the width estimate and recover the support of \(K\)
from its width on the remaining directions. Section~\ref{sec:lower}
combines the two estimates. We include proofs of the planar completion
and constant-width stability results in Appendix~\ref{sec:appendix}.

We write \(X\lesssim Y\) if \(X\le C Y\) for an absolute constant
\(C>0\), and \(X\asymp Y\) if \(X\lesssim Y\) and \(Y\lesssim X\).
Unless indicated
otherwise, angular integrals are over \(\TT=\R/(2\pi\Z)\) with respect
to Lebesgue measure \(d\theta\).

\section{Support functions and arc subdivisions}

\subsection{Planar mixed area}
Write \(u(\theta)=(\cos\theta,\sin\theta)\) and
\(h_L(\theta)=\max_{x\in L} x\cdot u(\theta)\).
Support functions add under Minkowski addition, and
\(h_{-L}(\theta)=h_L(\theta+\pi)\). Separation characterizes inclusion
by pointwise ordering of support functions. In particular,
\begin{equation}\label{support}
 \HH(L,M)=\norm{h_L-h_M}_\infty,\qquad
 h_{L-L}(\theta)=h_L(\theta)+h_L(\theta+\pi).
\end{equation}
The second function is the width of \(L\), whose maximum is the diameter
by maximization over projections of differences of points.
The support \(h_L\) is Lipschitz. At every differentiability point
the unique supporting point with normal \(u(\theta)\) is
\begin{equation}\label{point}
 h_L(\theta)u(\theta)+h_L'(\theta)u'(\theta).
\end{equation}
Indeed, for any maximizing \(x\), the function \(h_L-x\cdot u\)
has a minimum of zero at \(\theta\).

The distribution \(\mu_L=h_L+h_L''\) is a positive measure, and
\begin{equation}\label{area}
 P(L)=\int h_L=\int d\mu_L,\qquad
 A(L)=\frac12\int h_L\dd\mu_L.
\end{equation}
For a polygon, \(h_L''=-h_L\) between side normals, and the derivative
jumps by the side length at each side normal. The area formula then
sums the signed areas of triangles with apex at the origin. For a
general body, take nested inscribed polygons by refining boundary
partitions of vanishing mesh whose lengths approach the perimeter.
The supports converge uniformly and the polygons exhaust the interior,
so the areas converge. The measures converge on smooth test functions
by distributional convergence. Their masses are bounded by the first
formula for polygons, so convergence is weak and both formulas pass
to the limit.

Integration by parts gives the symmetric mixed area
\begin{equation}\label{mixed}
 V(L,M)=\frac12\int h_L\dd\mu_M
       =\frac12\int (h_Lh_M-h_L'h_M').
\end{equation}
One can justify the integration by convolving the supports with
smooth nonnegative periodic approximate identities of mass one.
The supports converge uniformly, the first derivatives in \(L^2\)
and the measures weakly. Positivity and symmetry give monotonicity
under inclusion in each argument. Expanding \eqref{area} yields
\begin{equation}\label{sum}
 A(L+M)=A(L)+2V(L,M)+A(M).
\end{equation}

\subsection{The subdivision polygons}

Set \(L_0=\pi/3\). At a corner \(v\) the outer normals form
a closed interval of length \(L_0\). Its endpoints
are the directions from the other two corners to \(v\). The opposite
interval consists of the radial directions of the arc centered at \(v\).
These three \emph{corner intervals} and three \emph{arc intervals}
alternate around \(\TT\). On a corner interval \(h_R=v\cdot u\), and
on its opposite \(h_R=1+v\cdot u\). Thus \(R\) has width one.
The derivatives match at the endpoints, so \(\mu_R\) has density zero
on the corner intervals and one on the arc intervals. Adding three
circular segments to the equilateral triangle gives
\(A(R)=(\pi-\sqrt 3)/2\).

\begin{lemma}\label{subdivision}
Subdivide the three arcs of \(R\) into pieces of positive central angles
\(2t_i\), and let \(T\) be the convex hull of the subdivision points
and corners. Then \(\diam T=1\) and
\begin{align}
 P(T)&=2\sum_i\sin t_i,&
 A(T)&=\frac12\left(\sum_i\sin(2t_i)-\sqrt 3\right),\label{chords}\\
 A(T-T)&=\sum_i\sin(2t_i),&
 V(T,-T)&=\frac{\sqrt 3}{2}.\label{chordmixed}
\end{align}
The vertices of \(T-T\) are the unit vectors in the directions of the
subdivision radii, including the endpoint radii, and their antipodes.
\end{lemma}

\begin{proof}
The corners realize the diameter of \(R\). The chord lengths are
\(2\sin t_i\), and the area removed from \(R\) along the \(i\)-th
chord is \(t_i-\tfrac12\sin(2t_i)\). Since \(\sum_i t_i=\pi/2\),
this gives \eqref{chords}.

On the interval of radial directions of the arc centered at \(v\), the opposite
support of \(T\) is attained at \(v\). Each chord normal bisects the
two adjacent radial directions. Between two successive chord normals
the common vertex supports \(T\), and at either end of the interval
the corner supports up to the nearest chord normal. Consequently
\(h_{T-T}\) is the cosine of the angular distance to the nearest
subdivision radius there. On a corner interval use the opposite
direction. Since all interval endpoints occur among the radii, this
is exactly the support function of the inscribed polygon described
in the lemma. Its central angles are \(2t_i\), each occurring twice.
Summing triangle areas from the origin gives \(A(T-T)\), and
\eqref{sum} gives the mixed area.
\end{proof}

Taking all \(t_i=a\) gives the perimeter and area in \eqref{parameters}.
Applying \eqref{sum} to \(K-K\) and using \eqref{chordmixed} for
\(H_n\) gives \eqref{split}. With any interval endpoint chosen as
angle zero, \(Q=H_n-H_n\) satisfies
\begin{equation}\label{regular}
 h_Q(\theta)=q_a(\theta):=\cos\dist(\theta,2a\Z),\qquad
 P(Q)=2p_n,\qquad A(Q)=3n\sin(2a).
\end{equation}
In particular \(q_a\) is \(a\)-Lipschitz.

\section{An exact area identity in the disk}\label{sec:identity}

For this section let \(B\subset\disk\) be any convex body with
\(P(B)=P(Q)=2p_n\) as in \eqref{regular}. Put \(h=h_B\) and \(\mu=h+h''\). Then
\begin{equation}\label{admissible}
 \frac12\le h\le 1,\qquad
 S:=1-h^2-(h')^2\ge 0\quad\text{almost everywhere}.
\end{equation}
Indeed, \eqref{point} gives the second assertion. For the first,
\(h\) is \(1\)-Lipschitz by inclusion in \(\disk\), and
\[
 \int (1-h)=2\pi\left(1-\frac{\sin a}{a}\right)
 \le \frac{\pi a^2}{3}<\frac14
 \qquad (0<a\le\pi/12).
\]
If \(h\) fell below \(1/2\), the integral over the interval of radius
\(1/2\) about a minimum would exceed \(1/4\).

Set
\begin{equation}\label{constants}
 \ca=\cos a,\quad \sa=\sin a,\quad
 k=\frac{\sa^3}{\sa-a\ca},\quad
 \lambda=\ca+k\frac{a}{\sa}.
\end{equation}
For \(1/2\le y\le 1\) define
\begin{equation}\label{functions}
 \Phi(y)=\frac{\arccos y}{\sqrt{1-y^2}},\quad \Phi(1)=1,\qquad
 F(y)=y-\lambda+k\Phi(y),\quad G(y)=-k\Phi'(y),
\end{equation}
where the quotient is taken for \(y<1\). Introduce the functional
\begin{equation}\label{energy}
 E(h)=\int (h-\ca)^2\dd\mu+\int S.
\end{equation}

\begin{proposition}\label{identity}
For \(B\subset\disk\) of perimeter \(2p_n\),
\begin{equation}\label{comparison}
 2\bigl(A(B)-A(Q)\bigr)
   =\int F(h)\dd\mu+\int G(h)S
   \asymp E(h).
\end{equation}
In particular the area difference is nonnegative, and it vanishes
if and only if \(E(h)=0\).
\end{proposition}

\begin{proof}
To obtain an identity of this form, integration by parts in the first
integral suggests requiring
\begin{equation}\label{cancellation}
 F'+G=1,\qquad yF(y)+(1-y^2)G(y)=y^2-\lambda y+k.
\end{equation}
The first equation gives the coefficient of \(-(h')^2\) in the area
formula. The second leaves only a perimeter term and a constant in
addition to \(h^2\). The functions in \eqref{functions} satisfy both
equations by
\[
 (1-y^2)\Phi'(y)=y\Phi(y)-1.
\]
We have \(k\asymp 1\) since
\(\sa-a\ca=\int_0^a t\sin t\dd t\).
The representation
\[
 \Phi(y)=\int_0^\infty\frac{dv}{\cosh v+y}
        =2\int_0^1\frac{dr}{1+y+(1-y)r^2}
\]
follows by \(r=\tanh(v/2)\) and evaluation of the last integral.
Differentiation under the first integral shows that \(-\Phi'\) and
\(\Phi''\) are continuous and strictly positive on \([1/2,1]\).
At the support value of a side of \(Q\),
\(\Phi(\ca)=a/\sa\) and
\(\Phi'(\ca)=(a\ca-\sa)/\sa^3\).
Thus the choice \eqref{constants} gives \(F(\ca)=F'(\ca)=0\).
Taylor's formula now yields, uniformly on this interval,
\begin{equation}\label{coercive}
 F(y)\asymp (y-\ca)^2,\qquad G(y)\asymp 1.
\end{equation}

Using \eqref{cancellation} we obtain
\begin{align}
 \int F(h)\dd\mu+\int G(h)S
 &=\int\bigl(hF(h)-F'(h)(h')^2+G(h)S\bigr)\notag\\
 &=\int\bigl(h^2-(h')^2-\lambda h+k\bigr)\notag\\
 &=2A(B)-\lambda P(B)+2\pi k.\label{exact}
\end{align}
For the first equality, smooth \(h\) as in \eqref{mixed}. Uniform
convergence of \(F(h)\) and \(F'(h)\) along the approximation,
weak convergence of the measures and \(L^2\) convergence of the
derivatives justify the limit. For almost every direction the supporting
point of \(Q\) is a vertex of norm one, and \(\mu_Q\) is concentrated
where \(q_a=\ca\). Thus the left side of \eqref{exact} vanishes for
\(Q\). Subtracting and using \eqref{coercive} proves \eqref{comparison}.
\end{proof}

\section{Recovering the angular variable}\label{sec:phase}

The measure term of \(E(h)\) penalizes curvature at support values
away from \(\ca\). The other term measures the failure of the equation
\(h^2+(h')^2=1\) along the cosine arcs. We need to control how these
errors affect the location of the arcs after a full turn.

\begin{lemma}\label{phase}
Let \(h\) be a Lipschitz function on \(\TT\) satisfying
\eqref{admissible} with \(\mu=h+h''\ge 0\) in the distributional sense.
Write \(E=E(h)\) as in \eqref{energy}. Then
\begin{equation}\label{coarse}
 1-\min h\lesssim a^2+E^{2/5}.
\end{equation}
There is an absolute \(\eta>0\) such that, if \(E\le\eta a^6\),
some \(\tau\in\R\) satisfies
\begin{equation}\label{free}
 \norm{h-q_a(\,\cdot-\tau)}_\infty\lesssim \frac{\sqrt E}{a}.
\end{equation}
Moreover, if \(t_0=\arccos h(0)\le a/4\) and \(E\le\eta a^6\), then
\begin{equation}\label{fixed}
 \norm{h-q_a}_\infty\lesssim \frac{\sqrt E}{a}+a t_0.
\end{equation}
\end{lemma}

\begin{proof}
We first suppose \(h\) smooth and use \(\mu\) also for the density
\(h+h''\). Set \(x=h'\) and \(t=\arccos h\). By \eqref{admissible},
\(|x|\le\sin t\) and \(t\) is \(1\)-Lipschitz. To include the points
where \(h=1\), observe that \(\arccos((1-\varepsilon)h)\) has
derivative bounded in absolute value by one for \(0<\varepsilon<1\),
and pass to the uniform limit.

\subsection*{Depth of a minimum}
Let \(M=1-\min h\). If \(M\ge 2(1-\ca)\), then
\(\ca-h\ge M/2\) at a minimum. The bound \(|x|\le\sqrt{2M}\)
gives an interval of length at least a constant times \(\sqrt M\)
on which \(\ca-h\ge M/4\). Integration by parts gives
\[
 E\ge\int(\ca-h)_+^2\dd\mu
   =\int(\ca-h)_+^2 h+2\int(\ca-h)_+ x^2
   \gtrsim M^{5/2}.
\]
This proves \eqref{coarse} since in the other case \(M\le a^2\).

Assume henceforth in the smooth argument that \(E\le\eta_1 a^6\)
for a sufficiently small absolute \(\eta_1\le 1\).
The case \(M\ge 2(1-\ca)\) would give \(E\gtrsim a^5\), so
\(M<2(1-\ca)\le a^2\). As \(1-\cos(2a)\ge a^2\), we have
\begin{equation}\label{bounds}
 0\le t\le 2a,\qquad |x|\le 2a,\qquad |h-\ca|\lesssim a^2.
\end{equation}

\subsection*{Control near a change of sign of the derivative}
Consider \(Z=(h-\ca)^2S\). By \eqref{bounds} and \(S'=-2x\mu\),
\[
 \int Z\lesssim a^4 E,\qquad
 \int |Z'|\le 2\int |x|\bigl(|h-\ca|S+(h-\ca)^2\mu\bigr)
             \lesssim aE.
\]
The mean plus the total variation bounds the maximum, so
\begin{equation}\label{product}
 \norm{(h-\ca)^2 S}_\infty\lesssim a E.
\end{equation}
For \(t\le a/2\) we have \(h-\ca\gtrsim a^2\), whence
\begin{equation}\label{nearpeak}
 S\lesssim E/a^3\le\eta_1 a^3.
\end{equation}
Since \(x^2=\sin^2t-S\) and \(\sin(a/3)\ge 0.32a\), decreasing
\(\eta_1\) if necessary gives
\begin{equation}\label{overlap}
 a/3\le t\le a/2\quad\Longrightarrow\quad |x|>a/4.
\end{equation}

On \(U=\{\theta:t\ge a/3,\ |x|\le a/8\}\) we have
\(S=\sin^2t-x^2\gtrsim a^2\). Hence
\begin{equation}\label{smallx}
 |U|\lesssim E/a^2,\qquad
 |t-a|\lesssim\frac{|h-\ca|}{a}
       \lesssim \frac{\sqrt E}{a^{3/2}}\quad\text{on }U.
\end{equation}
Here the first pointwise inequality uses the lower bound for \(\sin s\)
between \(t\) and \(a\), and the second uses \eqref{product}.
If \(\max t>a\), its maximizer minimizes \(h\) and belongs to \(U\).
Thus everywhere
\begin{equation}\label{overshoot}
 (t-a)_+\lesssim\frac{\sqrt E}{a^{3/2}}.
\end{equation}

\subsection*{Construction of an angle modulo \(2a\)}
For the function \(q_a\), one can read off the argument modulo \(2a\)
as \(t\) on a decreasing branch and \(2a-t\) on an increasing branch.
The estimates above allow us to interpolate between these choices
near a minimum. Near a maximum we use the signed angle from the
supporting point's radius vector to the normal \(u\).

Choose a smooth nondecreasing function
\(\varphi:\R\to[-1,1]\) equal to \(-1\) on \((-\infty,-1/8]\) and
to \(1\) on \([1/8,\infty)\), with bounded derivative. For
\(t\ge a/3\) set
\[
 f_1=a+(a-t)\varphi(x/a).
\]
Differentiating gives
\[
 f_1'=\frac{x}{\sin t}\varphi(x/a)
       +\frac{a-t}{a}\varphi'(x/a)(\mu-h).
\]
Off \(U\) in this region the error from one is
\(1-|x|/\sin t\le S/\sin^2t\lesssim S/a^2\).
On \(U\) the first term and the part involving \(h\) are bounded,
with total cost \(O(|U|)\). By \eqref{smallx} the integral of the
absolute value of the remaining term is bounded by
\[
 \frac{C}{a^2}\int |h-\ca|\dd\mu
 \le \frac{C}{a^2}\left(\int d\mu\right)^{1/2}\sqrt E
 \lesssim\frac{\sqrt E}{a^2},
\]
where \(\int d\mu=\int h\le 2\pi\). We conclude that
\begin{equation}\label{f1}
 \int_{\{t\ge a/3\}}|f_1'-1|
 \lesssim \frac{E}{a^2}+\frac{\sqrt E}{a^2}.
\end{equation}

For \(t\le a/2\) set
\[
 f_0=-\arctan(x/h),\qquad f_0'=1-\frac{h\mu}{h^2+x^2}.
\]
Using \(h\ge 1/2\) and \(h-\ca\gtrsim a^2\) here gives
\begin{equation}\label{f0}
 \int_{\{t\le a/2\}}|f_0'-1|
 \lesssim\int_{\{t\le a/2\}}d\mu\lesssim E/a^4.
\end{equation}
On the overlap \(a/3\le t\le a/2\), the sign of \(x\) is locally
constant by \eqref{overlap}. Subtracting \(2a\) from \(f_1\) where
\(x>0\) and leaving it unchanged where \(x<0\) gives the representative
\(\widetilde f_1=-\sgn(x)t\). Since \(\arctan(\sin t/h)=t\),
\begin{equation}\label{match}
 |\widetilde f_1-f_0|\lesssim \sin t-|x|
       =\frac{S}{\sin t+|x|}\lesssim S/a .
\end{equation}
Choose a smooth cutoff \(0\le\chi\le 1\) equal to zero for
\(t\le a/3\) and to one for \(t\ge a/2\), with
\(|\chi'|\lesssim 1/a\). On the overlap take the class of
\[
 f_0+\chi(t)(\widetilde f_1-f_0)\pmod{2a}.
\]
Use the class of \(f_0\) for \(t<a/3\) and of \(f_1\) for \(t>a/2\).
This gives a continuous \(f:\TT\to\R/(2a\Z)\) with smooth local
representatives. Their derivatives agree wherever both are defined.
The extra term from differentiating \(\chi(t)\) has integral in
absolute value at most \(C\int S/a^2\) by \eqref{match} and
\(|t'|\le 1\). Combining \eqref{f1} and \eqref{f0}, we get
\begin{equation}\label{phaseerror}
 \int |f'-1|
 \lesssim\frac{\sqrt E}{a^2}+\frac{E}{a^4}+\frac{E}{a^2}
 \lesssim\frac{\sqrt E}{a^2},
\end{equation}
where \(\sqrt E\le a^3\).

\subsection*{Comparison with the cosine profile}
We claim that
\begin{equation}\label{value}
 |h-q_a(f)|\lesssim\frac{\sqrt E}{a}
 \qquad\text{on }\TT.
\end{equation}
For \(t\le a/2\), we have \(|f_0|\le t\), so
\(q_a(f_0)=h/\sqrt{1-S}\). This differs from \(h\) by \(O(S)\)
because \(1-S\ge h^2\ge 1/4\). Interpolation changes the value of
\(q_a\) by at most \(C S\), by \eqref{match} and the Lipschitz bound
for \(q_a\). Now apply \eqref{nearpeak} and \(E/a^3\le\sqrt E/a\).

For \(t\ge a/2\) and \(|x|\le a/8\), \eqref{smallx} bounds both
\(|t-a|\) and \(|f_1-a|\) by \(C\sqrt E/a^{3/2}\).
Both \(h\) and \(q_a(f_1)\) therefore differ from \(\ca\) by at most
\(C\sqrt E/\sqrt a\), which suffices. For \(t\ge a/2\) and
\(|x|>a/8\) we have \(f_1=t\) or \(f_1=2a-t\). Thus
\(q_a(f_1)=\cos t\) for \(t\le a\). For \(a<t\le 2a\),
\[
 |\cos(2a-t)-\cos t|\le 4a(t-a),
\]
and \eqref{overshoot} proves \eqref{value} in the last case.

Lift \(f\) to a real function \(\widehat f\) on \([0,2\pi]\)
by joining successive local representatives by multiples of \(2a\).
By \eqref{phaseerror},
\[
 \bigl|\widehat f(\theta)-\widehat f(0)-\theta\bigr|
 \lesssim \sqrt E/a^2.
\]
Together with \eqref{value} and the \(a\)-Lipschitz bound for \(q_a\),
this proves \eqref{free} with \(\tau=-\widehat f(0)\).
If \(t_0\le a/3\), choose \(\widehat f(0)=f_0(0)\), whose absolute
value is at most \(t_0\). The same comparison proves \eqref{fixed}.

\subsection*{Passage to Lipschitz functions}
Convolve \(h\) with smooth nonnegative periodic approximate identities
of mass one. The bounds on \(h\) and positivity of \(\mu\) persist.
The pair \((h,h')\) stays in the closed unit disk under convolution
by convexity. The energies converge by uniform convergence of the
functions, weak convergence of their curvature measures and \(L^2\)
convergence of the derivatives. This proves \eqref{coarse} by passage
to the limit. Set \(\eta=\eta_1/2\). If \(E\le\eta a^6\), all sufficiently
fine smoothings have energy at most \(\eta_1 a^6\). The shifts in
\eqref{free} have a convergent subsequence modulo \(2a\). If also
\(t_0\le a/4\), the initial angles of the smoothings are at most
\(a/3\) eventually. Both conclusions follow on taking limits, including
when \(E=0\).
\end{proof}

The estimate without a prescribed angular origin already gives a
stability inequality for the disk problem. Write \(\rot_\tau\) for
rotation by \(\tau\) about the origin.

\begin{corollary}\label{diskcor}
Every convex body \(B\subset\disk\) with \(P(B)=2p_n\) satisfies
\[
 A(B)-A(Q)\gtrsim a^2\inf_{\tau\in\R}\HH(B,\rot_\tau Q)^2.
\]
\end{corollary}

\begin{proof}
Put \(h=h_B\) and \(E=E(h)\).
For \(E\le\eta a^6\) use \eqref{free} and Proposition~\ref{identity}.
For \(E>\eta a^6\), \eqref{coarse} gives
\begin{equation}\label{large}
 \norm{h-q_a}_\infty\lesssim a^2+E^{2/5}\lesssim \sqrt E/a .
\end{equation}
Indeed, \(a^3/\sqrt E\le \eta^{-1/2}\) and
\(a E^{-1/10}\le\eta^{-1/10}a^{2/5}\).
Apply \eqref{support} and Proposition~\ref{identity} again.
\end{proof}

\section{Alignment at the corners and the lower bound}\label{sec:lower}

We use the following planar facts. The area and distance assertions
are the Blaschke--Lebesgue inequality and the unit-width Euclidean
case of B\"or\"oczky and Sagmeister \cite[Theorem~1.3, arXiv version]{BS}.
In their estimate take the relative excess
\((A(W)-A(R))/A(R)\). Appendix~\ref{sec:appendix} gives a
self-contained proof.

\begin{proposition}\label{width}
Every convex body \(K\) of diameter one is contained in a convex body
\(W\) of constant width one. For every such \(W\) there is a placement
of \(R\) for which
\[
 A(W)\ge A(R),\qquad \norm{h_W-h_R}_\infty\lesssim A(W)-A(R).
\]
\end{proposition}

Let \(K\) have diameter one and perimeter \(p_n\). Put \(D=A(K)-a_n\),
\(B=K-K\) and \(h=h_B\). Then \(B\subset\disk\) and \(P(B)=2p_n\)
by \eqref{area}. Take a completion \(W\) as in
Proposition~\ref{width}. Since \(W-W=\disk\), \eqref{sum} gives
\(V(W,-W)=\pi/2-A(W)\). Thus \eqref{split} becomes
\begin{equation}\label{three}
 \begin{split}
 D={}&\tfrac12\bigl(A(B)-A(Q)\bigr)+A(W)-A(R)\\
    &+V(W,-W)-V(K,-K).
 \end{split}
\end{equation}
All three differences are nonnegative by Proposition~\ref{identity},
Proposition~\ref{width} and monotonicity of mixed area. In particular,
in the placement given by Proposition~\ref{width},
\begin{equation}\label{deficits}
 E(h)\lesssim D,\qquad \norm{h_W-h_R}_\infty\lesssim D.
\end{equation}

\begin{lemma}\label{corners}
In this placement, on each closed corner interval \(I\) of \(R\),
\[
 \sup_{\theta\in I}|h_K(\theta)-h_R(\theta)|\lesssim D.
\]
\end{lemma}

\begin{proof}
Set \(b=h_W-h_K\ge 0\). By \(-K\subset -W\) and \eqref{three},
\[
 \frac12\int b\dd\mu_{-W}
   =V(W,-W)-V(K,-W)\le D .
\]
To replace \(\mu_{-W}\) by \(\mu_{-R}\), use the symmetry in
\eqref{mixed} to transfer the difference to the support functions.
This gives
\begin{align*}
 \left|\int b\dd(\mu_{-R}-\mu_{-W})\right|
 &=\left|\int(h_{-R}-h_{-W})\dd(\mu_W-\mu_K)\right|\\
 &\le \bigl(P(W)+P(K)\bigr)\norm{h_R-h_W}_\infty\lesssim D,
\end{align*}
since \(P(W)=\pi\) and \(P(K)\le\pi\).
The measure \(\mu_{-R}\) has density one on \(I\), so some direction
\(u_*\) in its middle third has \(b\lesssim D\).

Let \(v\) be the corner and let \(y\in K\) support \(K\) in direction
\(u_*\). With \(u_1,u_2\) the endpoint directions of \(I\),
\[
 (y-v)\cdot u_*\ge -CD,\qquad
 (y-v)\cdot u_i\le CD\quad(i=1,2)
\]
by \eqref{deficits} and \(K\subset W\). Write
\(u_*=\alpha u_1+\beta u_2\). The sine rule gives
\(\sin(L_0/3)\le\alpha,\beta\le1/\sin L_0\).
Consequently both endpoint projections are also bounded below by
\(-C'D\). The fixed angle between \(u_1\) and \(u_2\) implies
\(|y-v|\lesssim D\). On all of \(I\), the inequalities
\(y\cdot u\le h_K\le h_W\) and \(h_R=v\cdot u\) now prove the claim.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{main}]
Choose any endpoint of a corner interval as angular origin, and
construct \(H_n\) in the copy of \(R\) just obtained. The opposite
direction is also a corner endpoint. Since \(R\) has width one,
Lemma~\ref{corners} yields
\[
 0\le 1-h(0)\lesssim D,\qquad
 t_0=\arccos h(0)\lesssim\sqrt D.
\]
If \(D\le\varepsilon a^6\), a sufficiently small absolute
\(\varepsilon>0\) ensures \(E(h)\le\eta a^6\) and \(t_0\le a/4\).
By \eqref{fixed},
\begin{equation}\label{aligned}
 \norm{h-q_a}_\infty\lesssim\sqrt D/a.
\end{equation}
If \(D>\varepsilon a^6\), \eqref{coarse} and \eqref{deficits} bound
the left side by \(C(a^2+D^{2/5})\), which gives \eqref{aligned}
by the calculation in \eqref{large} with \(D,\varepsilon\) in
place of \(E,\eta\).

On the corner intervals \(h_{H_n}=h_R\), so Lemma~\ref{corners}
controls the support difference there. On each arc interval,
\[
 (h_K-h_{H_n})(\theta)
 = h(\theta)-q_a(\theta)-(h_K-h_{H_n})(\theta+\pi).
\]
The last term is controlled on the opposite corner interval. Hence
\[
 d_n(K)\le\norm{h_K-h_{H_n}}_\infty
 \lesssim D+\sqrt D/a\lesssim\sqrt D/a ,
\]
where \(D\le\pi\) since \(K\) is contained in a unit disk.
This proves \(D\gtrsim a^2d_n(K)^2\) and gives congruence when \(D=0\).
\end{proof}

\section{Sharpness under the exact perimeter constraint}\label{sec:upper}

\begin{proof}[Proof of the upper bound in Theorem~\ref{main}]
We construct a subdivision polygon \(T\) as in
Lemma~\ref{subdivision}. The change of each half-angle on the first
arc will be small, but the accumulated displacement halfway along the
arc will be a fixed fraction of one subdivision. Set
\[
 m=\lfloor n/2\rfloor,\qquad \delta=\frac1{32},\qquad
 b=\frac{\delta a}{m}.
\]
On the first arc use \(m\) successive half-angles \(a+b\) followed
by \(m\) half-angles \(a-b\), and append one half-angle \(a\) if
\(n\) is odd. The loss in the sum of sines is
\begin{equation}\label{loss}
 \ell=2m\sin a(1-\cos b)\le\delta^2a^3/m.
\end{equation}
On the second arc split one half-angle \(a\) into \(r,a-r\).
Keep all other half-angles equal to \(a\). The gain in the sum is
\[
 \psi(r)=\sin r+\sin(a-r)-\sin a
        =4\sin(a/2)\sin(r/2)\sin((a-r)/2).
\]
Since \(\psi'(r)=\cos r-\cos(a-r)>0\) for \(0\le r<a/2\),
this gain increases from zero on \([0,a/2]\). On that interval,
\(\sin s\ge 0.9s\) for \(0\le s\le\pi/12\) gives
\(\psi(r)\ge a^2r/10\). By \eqref{loss}, \(\psi(a/2)>\ell\) even
for \(m=1\). There is a unique \(0<r<a/2\) with \(\psi(r)=\ell\), and
\begin{equation}\label{rbound}
 r\le 10\delta^2a/m .
\end{equation}
Each arc still subtends \(\pi/3\), and \eqref{chords} gives
\(P(T)=p_n\) exactly. The corners ensure \(\diam T=1\).

By Lemma~\ref{subdivision}, the vertices of \(T-T\) have norm one.
Thus \(S=0\) almost everywhere for its support. Each half-angle \(t_i\)
contributes two sides of length \(2\sin t_i\) with support \(\cos t_i\).
Since \(V(T,-T)=\sqrt 3/2\), \eqref{split} and \eqref{comparison} give
\begin{equation}\label{sharpdef}
 A(T)-a_n=\sum_i \sin t_i\,F(\cos t_i).
\end{equation}
For \(t_i=a\pm b,r,a-r\), respectively, the quantities
\(|\cos t_i-\cos a|\) are bounded by \(2ab,a^2,ar\) by the mean
value theorem. The unchanged angles contribute zero in \eqref{sharpdef}.
Using \eqref{coercive}, \eqref{rbound} and \(m\ge n/3\), we obtain
\begin{equation}\label{smalldef}
 A(T)-a_n\lesssim ma^3 b^2+ra^4+a^3r^2
              \lesssim a^5/m\lesssim a^6 .
\end{equation}

Take the initial radius of the first arc as angular origin.
The width of \(T\) equals one at the two angles
\[
 \theta_1=0,\qquad \theta_2=2m(a+b)=2ma+2\delta a .
\]
Their distance modulo \(2a\) is \(2\delta a\). Every isometric
copy of \(H_n\) has width \(q_a(\theta-\tau)\) for some \(\tau\),
since translations preserve widths and \(q_a\) is even. By the
triangle inequality on \(\R/(2a\Z)\), at least one of the two test
angles has distance at least \(\delta a\) from \(\tau+2a\Z\).
Thus the width discrepancy is at least \(1-\cos(\delta a)\).
It is bounded above by twice the Hausdorff distance by \eqref{support},
so
\begin{equation}\label{far}
 d_n(T)\ge \tfrac12(1-\cos(\delta a))\gtrsim a^2 .
\end{equation}
Combining \eqref{smalldef} and \eqref{far} yields \(c_n\lesssim a^2\).
In fact, the lower bound already proved forces \(d_n(T)\asymp a^2\)
and \(A(T)-a_n\asymp a^6\). Substituting \(a=\pi/(6n)\) completes
the proof.
\end{proof}

The same examples show that the factor \(a^2\) in
Corollary~\ref{diskcor} has optimal order. Indeed, \(B=T-T\) has
area excess \(2(A(T)-a_n)\) by \eqref{split}, and the two test
directions give \(\HH(B,\rot_\tau Q)\ge 1-\cos(\delta a)\) for every
\(\tau\).

\appendix
\section{Completion and stability at constant width}\label{sec:appendix}

We prove Proposition~\ref{width}. In the stability argument, the
curvature density of the Reuleaux triangle alternates between its two
extreme values. After a rotation, the first moments of the curvature
error control its integral on each of six intervals. This gives
a uniform bound for the support error in terms of the first variation
of area.

\subsection{Completion}

By Zorn's lemma, choose a maximal compact convex extension \(W\) of
\(K\) of diameter one. A chain has an upper bound given by the closure
of its union, which lies in the unit disk about any fixed point of \(K\).
We have
\begin{equation}\label{intersection}
 W=\bigcap_{y\in W}(y+\disk),
\end{equation}
since adjoining any point of the intersection and taking the convex
hull preserves diameter.

Fix \(x\in\partial W\) and a unit outer normal \(v\) at \(x\).
The active vectors \(x-y\) with \(y\in W\) and \(|x-y|=1\)
form a nonempty compact set by \eqref{intersection} and compactness.
Their pairwise angles are at most \(\pi/3\) because \(\diam W=1\),
so they generate a closed cone with extreme rays among the active
directions. We claim \(v\) belongs to this cone. Otherwise separation
gives a vector \(e\) with \(e\cdot v>0\) and \(e\cdot(x-y)\le 0\)
for every active center \(y\). Adding a small positive multiple of
\(x_0-x\), where \(x_0\in\operatorname{int}W\), makes the latter
inequalities uniformly strict while keeping \(e\cdot v>0\).
The strict inequalities persist in a neighborhood of the active
centers. Elsewhere \(|x-y|\) is uniformly less than one by compactness.
Expanding \(|x+s e-y|^2\) shows that \(x+s e\) belongs to every disk
for sufficiently small \(s>0\), contradicting the supporting line at
\(x\).

For every \(z\in W\) and active vector \(b=x-y\), the inequality
\(|x-z-b|\le 1\) yields \((x-z)\cdot b\ge |x-z|^2/2\).
In a nonnegative linear combination of active vectors representing
\(v\), the coefficients sum to at least one since \(|v|=1\).
Thus \((x-z)\cdot v\ge |x-z|^2/2\), or \(|x-v-z|\le 1\).
By \eqref{intersection}, \(x-v\in W\). This proves width one in
the direction \(v\), and \(v\) was arbitrary.

\subsection{The area minimum}

Write \(z=h_W=1/2+f\) for a body of constant width one.
The sum of its curvature measure and the antipodal translate is
Lebesgue measure. Hence the curvature measure has a density between
zero and one, so \(z''\) is bounded and \(z\in C^{1,1}\).
The function \(b=f+f''\) satisfies
\begin{equation}\label{conditions}
 |b|\le 1/2,\qquad b(t+\pi)=-b(t)\ \text{a.e.},\qquad \int bu=0.
\end{equation}
The moments follow by integration by parts. Conversely, for any
density satisfying \eqref{conditions}, put
\[
 f(t)=\int_0^t\sin(t-s)b(s)\dd s .
\]
The two moments make \(f\) and \(f'\) periodic. The sum
\(f(t)+f(t+\pi)\) solves the homogeneous equation \(y''+y=0\)
and is \(\pi\)-periodic, so it vanishes. The function \(z=1/2+f\)
is a support function. Indeed, with \(p=(zu+z'u')(\theta)\),
\[
 z(t)-p\cdot u(t)=\int_\theta^t\sin(t-s)(1/2+b(s))\dd s\ge 0
 \qquad (|t-\theta|\le\pi).
\]
For \(t<\theta\) the sign of the kernel compensates for the reversed
limits. The convex hull of all such \(p\) has support \(z\) and
width one. The homogeneous solutions added to \(f\) correspond to
translations. By \eqref{area} and antiperiodicity,
\begin{equation}\label{widtharea}
 A(W)=\frac{\pi}{4}+\frac12\int fb .
\end{equation}

Minimizers exist. After placing a point of each body at zero, its
support and first derivative are bounded in absolute value by one,
and the second derivative is uniformly bounded. Arzel\`a--Ascoli
gives a subsequence converging in \(C^1\). Width and area pass to
the limit by \eqref{mixed}, and the curvature bounds persist by
testing against smooth functions.

At a minimum, interpolate linearly from \(b\) to any other feasible
\(b_1\). Differentiating \eqref{widtharea} at the initial endpoint
and using symmetry of the operator \(1+d^2/dt^2\) gives
\(\int f(b_1-b)\ge 0\). To remove the moment constraints, let
\(\mathcal B\) consist of all measurable densities satisfying the
bound and antiperiodicity in \eqref{conditions}. The set
\[
 \mathcal C=\left\{\left(\int b_1u,\int fb_1\right):
                         b_1\in\mathcal B\right\}\subset\R^3
\]
is compact and convex. For compactness, the primitives starting at
zero are uniformly Lipschitz and admit a uniformly convergent
subsequence. Its limit has derivative in \(\mathcal B\) by integration
on intervals, and the displayed integrals converge by parts.
The projection onto the first two coordinates contains a neighborhood
of zero, as one sees by taking small first harmonics.

Add the upward vertical ray to \(\mathcal C\) and take a supporting
plane at \((0,\int fb)\), a boundary point by the first variation.
A minimizing linear functional has nonnegative last coefficient
because of the ray. This coefficient is positive because the origin
is interior to the projection. Normalizing it to one, we obtain
\(v\in\R^2\) such that \(b\) minimizes \(\int wb_1\) over
\(\mathcal B\), where \(w=f+v\cdot u\).
Since \(w\) is antiperiodic, the pointwise minimizer
\(-\sgn(w)/2\) belongs to \(\mathcal B\). Thus
\[
 w''+w=b=-\tfrac12\sgn(w)\qquad\text{a.e. on }\{w\ne 0\}.
\]
It follows that \((w')^2+w^2+|w|\) is constant. Indeed it is
absolutely continuous and its derivative vanishes almost everywhere
off the zeros by the equation and on the zeros because \(w'=0\)
almost everywhere there.

The constant is positive, since otherwise \(W\) would be a disk,
whose area exceeds \(A(R)\). By antiperiodicity there are zeros,
all simple with the same absolute slope \(d>0\). In local angle
starting at a zero, up to the next zero we have
\[
 |w(t)|=d\sin t+\frac{\cos t-1}{2}
   =\frac12\left(\frac{\cos(t-\ell/2)}{\cos(\ell/2)}-1\right),
 \qquad \ell=2\arctan(2d).
\]
The spacing is therefore \(\ell<\pi\), and sign reversal after a
half-turn implies \(\pi=m\ell\) for an odd integer \(m\ge 3\).
The mean of \(|w|\) is \(\tan(\ell/2)/\ell-1/2\), strictly increasing
in \(\ell\) by strict convexity of the tangent on \([0,\pi/2)\).
By \eqref{widtharea} and the moments,
\(A(W)=\pi/4-\tfrac14\int |w|\).

Centering \(R\) at the centroid of its equilateral triangle gives,
in local angle on each corner interval,
\begin{equation}\label{trianglef}
 f_R(t)=h_R(t)-1/2=\frac{\cos(t-L_0/2)}{\sqrt 3}-\frac12
 \qquad (0\le t\le L_0).
\end{equation}
The opposite values are given by antiperiodicity. This realizes
\(m=3\) and \(b_0=f_R+f_R''=-\sgn(f_R)/2\) almost everywhere.
It follows that every minimizer has \(m=3\), so its density is a
rotation of \(b_0\). This proves minimality and uniqueness up to
isometries.

\subsection{Linear stability of the minimum}

Suppose the ratio of the best Hausdorff distance to a copy of \(R\)
to the positive area excess were unbounded. Take a sequence along
which the ratio tends to infinity, suppressing the sequence index.
Matching one point bounds the distance by one, so the area tends
to \(A(R)\). By the compactness and uniqueness just proved, we may
pass to a subsequence and apply isometries so that
\(z\to h_R\) in \(C^1\), with \(R\) centered as in \eqref{trianglef}.
Then \(b\to b_0\) in \(L^1\). In fact \(b-b_0\) has fixed sign on
each arc or corner interval, and its integral there tends to zero
by integrating \(b-b_0=(z-h_R)+(z-h_R)''\).

Take the jumps of \(b_0\) at \(jL_0\), \(0\le j<6\), and let \(I_j\)
be the interval of length \(L_0\) centered at \(jL_0\).
We can rotate the reference triangle and these intervals by an angle
tending to zero to arrange \(\int_{I_0} b=0\) in the new coordinates.
Indeed, \(\int_{I_0+\tau}b\) is continuous in \(\tau\) and differs
from \(\int_{I_0+\tau}b_0\) by at most \(\norm{b-b_0}_1\).
The latter integral is \(\tau\) or \(-\tau\) with a fixed choice of
sign for \(|\tau|<L_0/2\). The intermediate value theorem yields
the required rotation. The \(L^1\) convergence persists by continuity
of translations in \(L^1\).

In the rotated coordinates write
\[
 g=b-b_0,\qquad M_j=\int_{I_j}g,\qquad
 J=\sum_{j=0}^5\int_{I_j}|t-jL_0|\,|g(t)|\dd t ,
\]
using representatives on \([-L_0/2,2\pi-L_0/2]\).
Then \(M_0=0\) and \(M_{j+3}=-M_j\) for \(0\le j<3\).
Replacing \(u\) by its central value on each interval in
\(\int gu=0\) costs at most \(J\), hence
\[
 \left|2\sum_{j=0}^2 M_j u(jL_0)\right|\le J.
\]
Linear independence of \(u(L_0)\) and \(u(2L_0)\) gives
\(|M_j|\lesssim J\) for every \(j\).

Translate \(W\) to match its support and derivative with those of
\(R\) at \(-L_0/2\). This leaves \(g\) unchanged. On the following
full turn the support difference is
\[
 H(t)=z(t)-h_R(t)=\int_{-L_0/2}^t\sin(t-s)g(s)\dd s .
\]
For fixed \(t\), the kernel extended by zero for \(s>t\) is bounded
by one and \(1\)-Lipschitz in \(s\). Replacing it by its central values
on the six intervals incurs an error of at most \(J\). The resulting
sum is bounded by \(\sum_j |M_j|\), so \(\norm{H}_\infty\lesssim J\).

Finally \(f_Rg=|f_R||g|\) because \(b_0=-\sgn(f_R)/2\) almost
everywhere. Formula~\eqref{trianglef} and the simple zeros at the
jumps give \(|f_R(t)|\gtrsim|t-jL_0|\) on \(I_j\). Expanding
\eqref{widtharea} and integrating by parts in the cross term yields
\[
 A(W)-A(R)=\int f_Rg+\frac12\int Hg
 \ge c_0 J-C_0 J\norm{g}_1
\]
for absolute constants \(c_0,C_0>0\). Since \(\norm{g}_1\to 0\),
the last expression eventually bounds a positive constant times
\(\norm{H}_\infty\) from below. This contradicts divergence of the
ratios and completes the proof of Proposition~\ref{width}.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}